\documentclass[12pt,reqno]{amsart}

\advance \topmargin by -\headheight
\advance \topmargin by -\headsep
\evensidemargin \oddsidemargin
\usepackage{amsmath,amsfonts,amssymb,amsthm}
\usepackage{mathtools,booktabs,url}
\usepackage{xcolor,tikz}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{173247}
\definecolor{jade}{HTML}{00695E}
\definecolor{rust}{HTML}{A44324}
\definecolor{slate}{HTML}{4A5B6B}
\definecolor{mist}{HTML}{E6F2F0}
\definecolor{sand}{HTML}{FDF2EC}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\U}{U_k}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\supp}{\operatorname{Supp}}
\newcommand{\ord}{\operatorname{ord}}

\title[Counting Egyptian fractions over all numerators]{Counting Egyptian fractions over all numerators via a truncated Vojta inequality}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}
\hypersetup{pdftitle={Counting Egyptian fractions over all numerators via a truncated Vojta inequality},pdfauthor={Xiyu Hu}}

\begin{document}

\begin{abstract}
Fix an integer \(k\ge1\). Via the rational-point specialization of
the truncated Vojta height inequality proved in the December~2026
OpenAI preprint, we show that the total number of \(k\)-term Egyptian
fraction representations with target denominator \(N\), summed over all
positive integer numerators \(m\), satisfies
\[
  \sum_{m=1}^{kN} f_k(m,N)\ll_{k,\varepsilon} N^\varepsilon
  \qquad (N\ge1,\ \varepsilon>0),
\]
where \(f_k(m,N)\) counts integer tuples \(1\le x_1\le\cdots\le x_k\)
with \(\sum_{i=1}^k 1/x_i = m/N\). Using an exact divisor-weight
identity compressing all numerators into \(f_k(1,N)\), the theorem
reduces to a uniform subpower count for rational points on the
nondegenerate reciprocal hypersurface whose coordinates have bounded
height and denominator primes constrained to a varying set \(S\).

Two geometric obstructions prevent a direct appeal to Vojta's
inequality: additional boundary components would expose the truncated
counting function to unconstrained numerator primes, and moving
algebraic constraints among solutions can fall inside a fixed
exceptional locus. We resolve the first via curve-level rigidity in
positive characteristic, proving that \(K_W+D\) is already
pseudo-effective for boundaries consisting solely of coordinate poles.
We resolve the second by using actual rational solutions to parametrize
a minimal constructible family \((B_0,T)\), and blowing up the relative
small diagonal on an \(r\)-fold fibre power. Each prime of pole
contact counts only once across all rows, whereas a residue collision
modulo a prime \(p\notin S\) forces a discrepancy contribution
\((r-1)d-1\) along the exceptional divisor, yielding a contradiction for
large \(r\). Combining this estimate at a fixed tail length with the
Curtiss--Soundararajan greedy remainder bound gives
\(\log f_k(1,1)=o(2^k)\) as \(k\to\infty\).
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For positive integers \(k,m,N\), let \(f_k(m,N)\) count the solutions
in positive integers of the Egyptian fraction equation
\begin{equation}\label{eq:egyptian}
  \frac{1}{x_1}+\cdots+\frac{1}{x_k}=\frac{m}{N},
  \qquad 1\le x_1\le\cdots\le x_k.
\end{equation}
We permit equal denominators and do not require \(\gcd(m,N)=1\). Since
\(1/x_i\le1\), any solution satisfies \(m\le kN\). The counting
problem \eqref{eq:egyptian} encompasses both the Erd\H{o}s--Straus
equation (\(k=3,m=4\)) and the classical enumeration of \(k\)-term
representations of unity (\(m=N=1\), Erd\H{o}s Problem~148). Two
fundamental asymptotic regimes govern \(f_k(m,N)\): fixing the length
\(k\) while \(N\to\infty\), and fixing \(m/N=1\) while \(k\to\infty\).

Our main result resolves the fixed-\(k\) problem simultaneously across
all positive numerators \(m\) at once by combining new geometric
rigidity and self-marking arguments with the rational-point
specialization of the truncated Vojta inequality recently proved
in~\cite[Theorem~A]{OAI} (stated as Theorem~\ref{thm:vojta} in
Section~\ref{sec:rows}).

\begin{theorem}\label{thm:main}
For every fixed integer \(k\ge1\) and every \(\varepsilon>0\),
\begin{equation}\label{eq:main}
  F_k(N):=\sum_{m=1}^{kN} f_k(m,N) \ll_{k,\varepsilon} N^\varepsilon
  \qquad (N\ge1).
\end{equation}
\end{theorem}

In particular, for a fixed \(k\), at most \(O_{k,\varepsilon}(N^\varepsilon)\)
distinct numerators \(m\le kN\) admit even a single \(k\)-term
expansion with denominator \(N\). Summing independent estimates over
\(1\le m\le kN\) would forfeit a factor of order \(N\); instead, the
multiplicities compress cleanly onto \(m=1\) through an exact
arithmetic identity.

Write \(\mathcal R_k(N)\) for the set of nondecreasing tuples
\(\mathbf a=(a_1,\ldots,a_k)\in\Z_{>0}^k\) counted by \(f_k(1,N)\),
and let \(\tau(g)\) denote the number of positive divisors of \(g\).
Scaling a solution \((x_1,\ldots,x_k)\) of \eqref{eq:egyptian} by
\(a_i=mx_i\) produces a tuple \(\mathbf a\in\mathcal R_k(N)\), and the
preimages of a given \(\mathbf a\in\mathcal R_k(N)\) correspond
bijectively to the divisors \(m\mid\gcd(a_1,\ldots,a_k)\) via
\(x_i=a_i/m\) (noting that \(a_1\le kN\) since \(1/N\le k/a_1\)). Thus
\begin{equation}\label{eq:gcd}
  F_k(N) = \sum_{\mathbf a\in\mathcal R_k(N)}
           \tau\bigl(\gcd(a_1,\ldots,a_k)\bigr)
         \le f_k(1,N)\max_{1\le g\le kN}\tau(g).
\end{equation}
Since \(\tau(g)\ll_\delta g^\delta\) for every \(\delta>0\) (for
primes \(p\ge2^{1/\delta}\) one uses \(v+1\le 2^v\le p^{\delta v}\),
and at the finitely many remaining primes
\(\sup_{v\ge0}(v+1)p^{-\delta v}<\infty\)), the sums \(F_k(N)\) and
\(f_k(1,N)\) enjoy equivalent subpower bounds. For \(k=1\),
\eqref{eq:gcd} gives \(F_1(N)=\tau(N)\), while for \(k=2\) the identity
\((a_1-N)(a_2-N)=N^2\) yields \(f_2(1,N)=(\tau(N^2)+1)/2\); thus Theorem~\ref{thm:main} is elementary for \(k\le2\).

For \(k\ge3\), existing elementary methods fall well short of
\(N^\varepsilon\). Building on divisor decompositions and lifting
methods, Browning and Elsholtz~\cite{BE11} obtained power bounds such
as \(f_3(m,N)\ll_\varepsilon N^{2/3+\varepsilon}\), which Elsholtz
and Tao~\cite{ET13} and Elsholtz and Planitzer~\cite{EP20,EP21}
sharpened to \(f_3(4,p)\ll p^{3/5}\) for primes \(p\), to
\(f_3(m,N)\ll_\varepsilon N^\varepsilon(N^3/m^2)^{1/5}\) in general,
and to improved power exponents for \(k\ge4\) via approximate
parametrizations. Why do elementary divisor arguments stall at positive
powers of \(N\)? Peeling off the smallest denominator \(x_1\) replaces
the target \(m/N\) by \((mx_1-N)/(Nx_1)\), whose new numerator
\(mx_1-N\) has prime factors completely decoupled from those of \(N\).
Each inductive reduction both destroys multiplicative structure and
roughly squares the effective denominator bound, leading to
exponentially growing powers of \(N\) in \(k\). Elsholtz and
Planitzer~\cite[Conjecture~1]{EP21} asked whether, for fixed \(m\) and
\(k\), the true upper bound sits at the divisor-function scale
\(\exp(O_{m,k}(\log N/\log\log N))\).

In the opposite asymptotic direction, fixing \(m=N=1\) and letting
\(k\to\infty\), any \(k\)-term representation of \(1\) has its prefix
constrained by the greedy remainder bound of Curtiss~\cite{Cur22} and
Soundararajan~\cite{Sou05} in terms of the shifted Sylvester sequence
\(u_0=1\), \(u_{j+1}=u_j(u_j+1)\). Setting
\(c_0=\lim_{j\to\infty} u_j^{2^{-j}}\approx 1.5979\), Elsholtz and
Planitzer~\cite[Corollary~3(2)]{EP21} combined prefix bounds with their
four-term estimate to show \(f_k(1,1)<c_0^{(2/5+\varepsilon)2^{k-1}}\)
for \(k\ge k(\varepsilon)\), while Konyagin~\cite{Kon14} proved the
double-exponential lower bound
\(f_k(1,1)\ge \exp\bigl(\exp\bigl((\tfrac{(\log2)(\log3)}{3}+o(1))k/\log k\bigr)\bigr)\)
even for strictly increasing denominators. Because elementary methods
lose a positive power of \(N\) on any fixed tail, they inevitably leave
a positive fraction of \(2^k\log c_0\) in \(\log f_k(1,1)\). Combining
Theorem~\ref{thm:main} on a tail of fixed length \(s\) with the
Curtiss--Soundararajan bound removes that leading double-exponential
constant.

\begin{corollary}\label{cor:tail}
As \(k\to\infty\), \(\log f_k(1,1)=o(2^k)\). The same upper bound holds
for the count of representations of \(1\) with strictly increasing
denominators \(1\le x_1<\cdots<x_k\) (for \(k\ge3\), where this count
is at least \(1\)).
\end{corollary}

A natural question is why the truncated Vojta inequality of~\cite{OAI}
does not yield Theorem~\ref{thm:main} by a routine application, and
what underlying structure allows the proof to succeed. Normalizing
\(t_i=a_i/N\) maps \(\mathcal R_k(N)\) injectively into the rational
points of the nondegenerate reciprocal hypersurface
\(U_k\subset\mathbb G_m^k\) defined by \(\sum_{i=1}^k t_i^{-1}=1\) with
no vanishing proper subsum, all having denominator primes inside
\(S=\{p:p\mid N\}\). Unlike a classical \(S\)-unit equation, however,
\(S\) varies with \(N\) and carries logarithmic weight
\(\wt(S)\le\log N\); hence \(S\) cannot be relegated to the fixed
finite set of bad primes permitted in Theorem~\ref{thm:vojta}, while
numerator primes of \(t_i\) remain completely arbitrary. On a single
copy of \(U_k\) (of dimension \(k-1\)), the truncated contact term
\(N^{(1)}(D,P)\) therefore offers no direct contradiction against the
canonical height when \(k\ge3\).

To break this impasse, one hopes to imitate height-repulsion arguments
such as McKinnon's~\cite[Theorem~3.1]{McK11} on a high Cartesian power
\(U_k^r\), clustering many solutions into a single residue class modulo
a prime \(p\notin S\) of size \(N^\theta\) and blowing up the small
diagonal \(\Delta\) so that the exceptional divisor \(E\) carries
large multiplicity \((c-1)\) while \(N^{(1)}(D',P')\) counts each
prime of \(S\) only once across all rows. Two genuine geometric barriers
obstruct this naive scheme:
\begin{enumerate}
\item \emph{The boundary prime barrier.} On a smooth projective
compactification \(W\) of \(U_k^r\) (or a subvariety thereof),
standard log-canonical positivity statements typically enlarge the
boundary \(D\) by coordinate zero divisors or interior resolution
components. Any such extra divisor in \(D'\) would detect the
unconstrained numerator primes of \(t_i\) and destroy the bound
\(N^{(1)}(D',P')\le \wt(S)+O(1)\).
\item \emph{The moving exceptional locus barrier.} Theorem~\ref{thm:vojta}
holds only outside a proper closed subset \(Z\subset W'\). Nothing
prevents \(Z\) from containing the \(r\)-th power of a lower-dimensional
subvariety whose defining equations move with \(N\) (for instance, a
line or curve of small degree whose coefficients grow with \(N\)). On a
fixed Cartesian power \(U_k^r\), such moving relations can trap every
sample tuple inside \(Z\).
\end{enumerate}

The architecture of our proof directly dismantles both barriers. First,
Section~\ref{sec:rigidity} isolates an algebraic rigidity property of
the reciprocal equation on curves (Lemma~\ref{lem:fixed}) valid in
positive characteristic, and pushes it through Frobenius deformation to
prove Proposition~\ref{prop:pe}: on any smooth projective variety
birational to a subvariety of \(U_k^q\), the log canonical divisor
\(K_W+D\) is already pseudo-effective when \(D\) consists \emph{solely}
of the reduced coordinate pole divisors, with no zero divisors added.
Second, Section~\ref{sec:marking} captures moving algebraic constraints
by minimizing the lexicographic pair \((d,e)=(\max_b \dim T_b,\dim B_0)\)
over constructible families \(T\subset B_0\times U_k\) whose base
parameters \(b_H\in B_0(\Q)\cap\A_H^\ell\) are themselves tuples of
rational solutions. Marking the family by actual solutions preserves
both the height bounds and the denominator prime set \(S_H\), while
minimality of \(d\) forces any dense subset \(C_H\) to escape every
fixed constructible set of smaller dimension (Lemma~\ref{lem:escape}).
Sections~\ref{sec:diag} and~\ref{sec:prime} then perform the diagonal
blow-up relative to \(B_0\) on \(W^\circ=T\times_{B_0}\cdots\times_{B_0}T\),
matching a non-diagonal tuple \(P\) with a rational diagonal companion
modulo a good prime \(p\notin S_H\) so that both share a
\(\Q\)-component without assuming geometric irreducibility of the
fibres of \(T\to B_0\).

Finally, we record the exact external dependence and limitations of the
method, analyzed in detail in Section~\ref{sec:limits}. The proofs of
Theorems~\ref{thm:main} and~\ref{thm:rows} and Corollary~\ref{cor:tail}
rely on Theorem~\ref{thm:vojta}, the degree-one specialization over
\(\Q\) of~\cite[Theorem~A]{OAI} (establishing this case of Vojta's
truncated height inequality~\cite[Conjecture~2.3]{Voj98}). That
December~2026 preprint is recently released and has not yet undergone
traditional peer review; it is accompanied by Lean~4 formalization
files whose kernel-replay verification has been independently logged
on Andrew Sutherland's verification page (\href{https://math.mit.edu/~drew/abc/}{\texttt{math.mit.edu/\string~drew/abc}},
reporting kernel replay across the Lean modules alongside the usual
caveat that correspondence between formalized definitions and the
natural-language manuscript must be assessed separately). The present
paper treats~\cite[Theorem~A]{OAI} as a cited external theorem, does not
re-verify its proof or formalization, and requires no effectivity
assertion from it; our geometric--arithmetic framework in
Sections~\ref{sec:rigidity}--\ref{sec:prime} is self-contained. On the
quantitative side, reaching the Elsholtz--Planitzer scale
\(\exp(O_{m,k}(\log N/\log\log N))\) would require letting the power
exponent \(\eta\) decay like \(1/\log\log H\), which forces the fibre
power \(r\) to grow with \(H\) and hence demands explicit control over
how the resolution, the exceptional set \(Z\), and the \(O(1)\) term
in~\eqref{eq:V} depend on \(r\). Similarly, Corollary~\ref{cor:tail} does
not reach \(\log f_k(1,1)\ll (2-\delta)^k\) because the implied
constant \(C_s\) in Theorem~\ref{thm:main} is uncontrolled as the tail
length \(s\to\infty\).

\medskip\noindent\textbf{Organization of the paper.}
Section~\ref{sec:rows} states the rational-point specialization of
\cite[Theorem~A]{OAI} (Theorem~\ref{thm:vojta}), formulates the
uniform rational-row estimate (Theorem~\ref{thm:rows}), deduces
Theorem~\ref{thm:main}, and outlines the proof. Section~\ref{sec:rigidity}
establishes pseudo-effectivity of \(K_W+D\) with pole-only boundary.
Section~\ref{sec:marking} constructs minimal self-marked families and
proves the exceptional-set escape lemma. Section~\ref{sec:diag} builds
the blow-up of the relative small diagonal and derives the upper bound
on \(h_E(P')\). Section~\ref{sec:prime} constructs a prime congruence
cluster forcing diagonal contact modulo \(p\) and completes the proofs
of Theorems~\ref{thm:rows} and~\ref{thm:main}. Section~\ref{sec:limits}
proves Corollary~\ref{cor:tail} and discusses the scale obstructions.
Throughout, \(\log\) denotes the natural logarithm, and \(X\ll_\alpha Y\)
(or \(X=O_\alpha(Y)\)) means \(|X|\le C Y\) for a constant \(C>0\)
depending at most on the indicated parameters \(\alpha\).

\medskip\noindent\textbf{AI Statement.}
The author first encountered this circle of unit-fraction problems as
Problem~1 on Day~2 of the 2011 Chinese National Mathematical Olympiad
Training Camp, where only a qualitative treatment of a related
question was needed without quantitative control over the bounds.
Systematic AI-assisted experiments on the quantitative counting problem
began in September~2026, initially exploring restricted fixed-term
regimes such as \(k=3\) and \(k=4\); those preliminary attempts did not
yield the general subpower estimate. After the author recognized that a
proof over all numerators should be achievable via Vojta's truncated
height inequality, the main geometric and arithmetic argument presented
here was generated with OpenAI's GPT-6.3 in roughly thirty minutes.
Subsequent rewriting, structural reorganization, mathematical
exposition, and preparation of the TikZ figures were carried out with
Google's Gemini~4~Neon. This manuscript was generated primarily by AI.
The author understands only parts of the argument and has not
independently verified the proof in full. The author takes
responsibility for the content of this manuscript.

\section{Rational rows with common denominator primes}\label{sec:rows}

Write \([k]=\{1,\ldots,k\}\) and consider the locally closed
subvariety \(\U\subset\mathbb G_m^k\) defined over \(\Q\) by
\begin{equation}\label{eq:U}
  \U=\left\{t=(t_1,\ldots,t_k)\in\mathbb G_m^k:\
     \sum_{i=1}^k t_i^{-1}=1,\quad
     \sum_{i\in I} t_i^{-1}\ne1\ \text{for every }I\subsetneq[k]\right\}.
\end{equation}
Notice that \(\sum_{i\in I} t_i^{-1}\ne1\) for every \(I\subsetneq[k]\)
is equivalent to \(\sum_{j\in J} t_j^{-1}\ne0\) for every nonempty
\(J\subseteq[k]\). Thus \(\U\) is a smooth geometrically integral
affine open subvariety of a hyperplane in \(\mathbb G_m^k\) (under the
inversion map \(t_i\mapsto t_i^{-1}\)), of dimension \(k-1\).

For a finite set \(S\) of rational primes, define its logarithmic weight
\[
  \wt(S):=\sum_{p\in S}\log p.
\]
For a rational number \(x=a/b\) in lowest terms (\(\gcd(a,b)=1\),
\(b\ge1\)), write \(h(a/b)=\log\max(|a|,|b|)\) for its logarithmic
Weil height, and \(v_p\) for the usual \(p\)-adic valuation with
\(v_p(p)=1\).

We first state the external Diophantine input used in our argument,
which is the rational-point specialization of~\cite[Theorem~A]{OAI}
(establishing the degree-one case over \(\Q\) of Vojta's truncated
height conjecture~\cite[Conjecture~2.3]{Voj98}).

\begin{theorem}[{\cite[Theorem~A]{OAI}}, degree-one case over \(\Q\)]\label{thm:vojta}
Let \(X/\Q\) be a smooth projective geometrically integral variety, let
\(D\) be a reduced simple normal crossings divisor on \(X\) over \(\Q\),
and let \(L\) be a big line bundle on \(X\). Then for every rational
number \(\alpha>0\), there exists a proper closed subset \(Z\subset X\)
over \(\Q\), containing \(\supp D\), such that
\begin{equation}\label{eq:V}
  h_{K_X+D}(P)\le N^{(1)}(D,P)+\alpha h_L(P)+O(1)
  \qquad \bigl(P\in X(\Q)\setminus Z\bigr),
\end{equation}
where \(h_{K_X+D}\) and \(h_L\) are logarithmic Weil heights, and the
implied constant depends on \(X,D,L,\alpha\) and the choices of
height functions.
\end{theorem}

Here \(N^{(1)}(D,P)\) is defined on a fixed proper model \(\mathcal X\)
of \(X\) over \(\Z[1/M_0]\) (with reduced closure \(\mathcal D\) of
\(D\)): outside the finitely many primes dividing \(M_0\), each
\(P\in X(\Q)\setminus\supp D\) extends uniquely to a section
\(\mathcal P:\operatorname{Spec}\Z[1/M_0]\to\mathcal X\) not
contained in \(\mathcal D\), and
\[
  N^{(1)}(D,P)=\sum_{\substack{p\nmid M_0\\ \bar P_p\in\supp\bar D_p}}
               \log p.
\]
Each prime \(p\) at which the mod-\(p\) reduction \(\bar P_p\) meets
\(\mathcal D\) contributes \(\log p\) only once, regardless of
multiplicity or whether \(\bar P_p\) lands on an intersection of
boundary components; changing the proper model or the finite set of
bad primes alters \(N^{(1)}(D,P)\) by \(O(1)\). Indeed, taking base
field \(K=\Q\), degree bound \(r=1\) (so \(F=\Q(P)=\Q\) has
logarithmic discriminant \(d(\Q)=\log|\operatorname{Disc}(\Q)|/1=0\)),
the finite set of places \(S_0=\{\infty\}\cup\{p:p\mid M_0\}\), and
observing that our smooth projective geometrically integral \(X/\Q\)
and reduced simple normal crossings divisor \(D\) satisfy the smooth
proper integral and geometric normal crossings hypotheses
of~\cite[Theorem~A]{OAI} (which holds for any choice of Weil heights up
to an additive \(O(1)\) constant), inequality~\eqref{eq:V} follows
directly as a special case of~\cite[Theorem~A]{OAI}. We require no
effectivity assertion from~\cite{OAI}.

With Theorem~\ref{thm:vojta} in place, we state the main uniform
counting theorem for rational rows on \(\U\).

\begin{theorem}\label{thm:rows}
Fix \(k\ge1\) and \(A,B>0\). For any real \(H\ge2\) and any finite set
of primes \(S\) satisfying \(\wt(S)\le B\log H\), set
\[
  \A(H,S):=\bigl\{t\in\U(\Q):\ h(t_i)\le A\log H,\ \
           v_p(t_i)\ge0\ \text{for all }i\in[k]\text{ and }p\notin S\bigr\}.
\]
Then for every \(\varepsilon>0\),
\[
  \#\A(H,S)\ll_{k,A,B,\varepsilon} H^\varepsilon,
\]
uniformly in \(S\).
\end{theorem}

Neither the signs nor the ordering of the coordinates \(t_i\) are
restricted in \(\A(H,S)\), and the prime factors of the numerators of
\(t_i\) are completely unconstrained. The nondegeneracy condition in
\eqref{eq:U} excluding vanishing subsums is indispensable: without it,
the integral triples \((1,z,-z)\) with \(1\le z\le H\) already yield
\(\lfloor H\rfloor\) points for \(A=1\) and \(S=\varnothing\).
Moreover, because the prime set \(S\) in Theorem~\ref{thm:rows} varies
with \(H\) and has weight up to \(B\log H\), it can never be absorbed
into the fixed bad-prime set dividing \(M_0\) in Theorem~\ref{thm:vojta}.

\begin{proof}[Deduction of Theorem~\ref{thm:main} from Theorem~\ref{thm:rows}]
The case \(k=1\) gives \(F_1(N)=\tau(N)\ll_\varepsilon N^\varepsilon\)
directly, so fix \(k\ge2\) and \(\varepsilon>0\). By \eqref{eq:gcd}
and the bound \(\tau(g)\ll_\varepsilon g^{\varepsilon/2}\) applied to
\(g\le kN\), it suffices to show \(f_k(1,N)\ll_{k,\varepsilon} N^{\varepsilon/2}\)
for \(N\ge1\).

Given \(\mathbf a=(a_1,\ldots,a_k)\in\mathcal R_k(N)\), set
\(t_i=a_i/N\). Positivity of \(a_i\) guarantees \(t\in\U(\Q)\), and
\(v_p(t_i)=v_p(a_i)-v_p(N)\ge0\) whenever \(p\nmid N\). Taking
\(S=\{p:p\mid N\}\), we have \(\wt(S)\le\log N\le\log(2N)\). To bound
\(h(t_i)\), put \(L_0=N\) and \(L_j=N\prod_{i=1}^j a_i\) for
\(1\le j\le k\). For each \(0\le j<k\), the remaining sum
\(\frac{1}{N}-\sum_{i=1}^j\frac{1}{a_i}=\sum_{i=j+1}^k\frac{1}{a_i}\)
is strictly positive with denominator dividing \(L_j\), whence
\[
  \frac{1}{L_j}\le \frac{1}{N}-\sum_{i=1}^j\frac{1}{a_i}
  \le \frac{k-j}{a_{j+1}},
\]
so \(a_{j+1}\le kL_j\) and \(L_{j+1}=L_j a_{j+1}\le kL_j^2\). By
induction, \(L_j\le k^{2^j-1}N^{2^j}\) for \(0\le j\le k\), and
consequently
\[
  N\le a_i\le a_k\le kL_{k-1}\le k^{2^{k-1}}N^{2^{k-1}}.
\]
Thus \(h(t_i)\le\log a_i\le A(k)\log(2N)\) for a constant \(A(k)>0\)
depending only on \(k\). Taking \(H=2N\ge2\), \(B=1\), and
\(A=A(k)\), the injective map \(\mathbf a\mapsto(a_i/N)_{i=1}^k\)
embeds \(\mathcal R_k(N)\) into \(\A(2N,S)\). Theorem~\ref{thm:rows}
with exponent \(\varepsilon/2\) yields
\(f_k(1,N)\ll_{k,\varepsilon}(2N)^{\varepsilon/2}\ll_{k,\varepsilon}N^{\varepsilon/2}\),
completing the proof.
\end{proof}

\medskip\noindent\textbf{Overview of the proof of Theorem~\ref{thm:rows}.}
Suppose for contradiction that \(\#\A(H,S_H)\ge H^{\eta_0}\) along a
sequence \(H\to\infty\) for some fixed \(\eta_0>0\). Selecting a prime
\(p\notin S_H\) of size \(H^\theta\) (with \(\theta=\eta/(2k)\)) and
applying the pigeonhole principle modulo \(p\) produces a large subset
\(C_H\) of rows congruent modulo \(p\). If we form \(r\)-tuples of
rows from \(C_H\), their mod-\(p\) collision lifts to a point on the
exceptional divisor \(E\) of a blow-up of the small diagonal, adding at
least \(\log p\) to \(h_E(P')\). Comparing the discrepancy coefficient
\((r-1)d-1\) of \(E\) in the log canonical divisor against
Theorem~\ref{thm:vojta} will force
\(((r-1)d-1)\log p\le\wt(S_H)+\log H+O(1)\), a contradiction once
\(r\) is chosen sufficiently large.

Two obstacles must be cleared before this height comparison works. First,
to ensure \(N^{(1)}(D',P')\le \wt(S_H)+O(1)\) without picking up
uncontrolled numerator primes, we need pseudo-effectivity of \(K_W+D\)
using \emph{only} coordinate poles as the boundary \(D\).
Section~\ref{sec:rigidity} proves this rigidity for arbitrary algebraic
subvarieties of \(\U^q\). Second, to prevent a fixed exceptional set
\(Z\) from absorbing all \(r\)-tuples via moving algebraic relations
that depend on \(H\), Section~\ref{sec:marking} parametrizes the minimal
locus supporting positive-power many solutions using tuples of actual
solutions themselves, and establishes an escape lemma showing that
\(C_H^r\) must avoid \(Z\) over \(\Q\). Sections~\ref{sec:diag}
and~\ref{sec:prime} then assemble the blow-up geometry and the
congruence clustering to reach the contradiction.

\section{Rigidity with prescribed poles}\label{sec:rigidity}

In order to keep numerator primes invisible to the truncated counting
function \(N^{(1)}\), we cannot include coordinate zero divisors in the
boundary divisor \(D\). The purpose of this section is to show that the
reciprocal relation in \(\U\) makes \(K_W+D\) pseudo-effective even
when \(D\) consists solely of coordinate poles, and even when rows are
coupled by arbitrary algebraic relations. We first isolate the curve-level
finiteness mechanism over an arbitrary algebraically closed field; the
positive-characteristic validity of this lemma drives the deformation
argument in Proposition~\ref{prop:pe}.

\begin{lemma}\label{lem:fixed}
Let \(C\) be a smooth projective integral curve over an algebraically
closed field \(F\), let \(P_1,\ldots,P_k\) be effective divisors on
\(C\), and let \(z\in C(F)\setminus\bigcup_{i=1}^k\supp P_i\). Fix
\(c=(c_1,\ldots,c_k)\in\U(F)\). Then there are only finitely many
tuples \((f_1,\ldots,f_k)\) of rational functions on \(C\) such that
\[
  f_i\in H^0\bigl(C,\OO_C(P_i)\bigr),\qquad
  f_i(z)=c_i,\qquad
  \sum_{i=1}^k\frac{1}{f_i}=1\quad\text{in }F(C).
\]
\end{lemma}

\begin{proof}
For \(k=1\), the equation \(1/f_1=1\) forces \(f_1=1\), so assume
\(k\ge2\). Identify each \(V_i:=H^0(C,\OO_C(P_i))\) with a
finite-dimensional \(F\)-vector space of rational functions on \(C\).
Since \(z\notin\supp P_i\), every function in \(V_i\) is regular at
\(z\), so evaluation \(F_i\mapsto F_i(z)\) is a well-defined linear
functional on \(V_i\). Inside the projective product
\(\Pi:=\prod_{i=1}^k\PP(V_i\oplus F)\) with homogeneous coordinates
\([F_i:s_i]\), consider the closed subscheme \(S\subset\Pi\) cut out by
\begin{equation}\label{eq:compact}
  F_i(z)=s_ic_i\quad(1\le i\le k),\qquad
  \sum_{i=1}^k s_i\prod_{j\ne i}F_j = \prod_{j=1}^k F_j.
\end{equation}
Expanding both sides of the second identity in an \(F\)-basis of
\(H^0(C,\OO_C(\sum_{i=1}^k P_i))\) exhibits \eqref{eq:compact} as a
finite system of multihomogeneous polynomial equations on \(\Pi\).

Let \(([F_1:s_1],\ldots,[F_k:s_k])\in S(F)\) be any \(F\)-point. No
\(F_i\) can be the zero function: if \(F_i=0\), then \(0=F_i(z)=s_ic_i\)
together with \(c_i\ne0\) (from \(c\in\U(F)\subset\mathbb G_m^k(F)\))
would force \(s_i=0\), which is excluded from \(\PP(V_i\oplus F)\).
Consequently \(\prod_{j=1}^k F_j\) is a nonzero element of the function
field \(F(C)\). Dividing the second equation of \eqref{eq:compact} by
\(\prod_{j=1}^k F_j\) in \(F(C)\) \emph{before} evaluating at \(z\)
gives, with \(I:=\{i\in[k]:s_i\ne0\}\),
\[
  1=\sum_{i\in I}\frac{s_i}{F_i}\qquad\text{in }F(C).
\]
(Note that evaluating \eqref{eq:compact} directly at \(z\) when some
\(s_i=0\) would degenerate to \(0=0\).) For each \(i\in I\), both
\(s_i\ne0\) and \(c_i\ne0\), so \(F_i(z)=s_ic_i\ne0\); hence every term
\(s_i/F_i\) is regular at \(z\) with value \(s_i/(s_ic_i)=1/c_i\).
Evaluating at \(z\) yields \(1=\sum_{i\in I}1/c_i\). Since
\(c\in\U(F)\), definition \eqref{eq:U} forces \(I=[k]\), i.e.,
\(s_i\ne0\) for all \(i\in[k]\).

Thus \(S(F)\) is contained in the open affine chart
\(U_0:=\prod_{i=1}^k\{s_i\ne0\}\subset\Pi\). Because \(F\) is
algebraically closed, any closed point of \(S\) lies in \(S(F)\), so
the closed subset \(S\) is disjoint from \(\Pi\setminus U_0\) and hence
lies wholly in \(U_0\). Being both proper and affine of finite type over
\(F\), \(S\) is finite. Every solution \((f_1,\ldots,f_k)\) corresponds
to the \(F\)-point \(([f_1:1],\ldots,[f_k:1])\in S(F)\), proving
finiteness.
\end{proof}

We now lift Lemma~\ref{lem:fixed} to varieties over \(\C\) via
Frobenius morphisms in positive characteristic.

\begin{proposition}\label{prop:pe}
Let \(W\) be a smooth projective integral variety over \(\C\). Suppose
that \(\Phi:W\to(\PP^1)^{kq}\) is a morphism birational onto its image
whose \(q\) rows lie in \(\U\) at the generic point of \(W\). Let
\(D\) be the reduced union of the coordinate pole divisors
\(\Phi_i^*(\infty)\) (\(1\le i\le kq\)), and assume \(D\) has simple
normal crossings. Then \(K_W+D\) is pseudo-effective.
\end{proposition}

Here pseudo-effectivity means membership of the numerical class of
\(K_W+D\) in the closure of the cone generated by effective divisors.
In particular, Proposition~\ref{prop:pe} applies to log resolutions of
arbitrary subvarieties of \(\U^q\), regardless of algebraic relations
between the rows, without adjoining coordinate zero divisors to \(D\).

\begin{proof}
If \(\dim W=0\), then \(K_W=D=0\) and the assertion is trivial; assume
\(w:=\dim W\ge1\). Since \(\Phi\) maps the generic point of \(W\) into
\(\U^q\subset\mathbb G_m^{kq}\), no coordinate \(\Phi_i\) is
identically \(\infty\), so each \(\Phi_i^*(\infty)\) is an effective
Cartier divisor supported on \(D\). Let \(M\ge1\) be an integer such
that \(\Phi_i^*(\infty)\le MD\) for every \(1\le i\le kq\). Because
\(\U^q\) is locally closed in \((\PP^1)^{kq}\) and \(\Phi\) is
birational onto its image \(\Phi(W)\subset\overline{\U^q}\), there is
a dense open subset \(W_0\subset W\) such that \(\Phi|_{W_0}\) is an
isomorphism onto a locally closed subvariety of \(\U^q\); in particular,
\(W_0\cap D=\varnothing\).

By the duality theorem of Boucksom, Demailly, P\u{a}un and
Peternell~\cite[Theorem~0.2]{BDPP} (Theorem~2.2 of the preprint),
pseudo-effectivity of \(K_W+D\) follows once \((K_W+D)\cdot C\ge0\) for
every strongly movable curve class \(C\) on \(W\). Strongly movable
classes are generated by pushforwards of general complete intersection
curves on smooth projective modifications \(\mu:\widetilde W\to W\);
since general complete intersection curves pass through general points
of \(\widetilde W\), we may choose them to meet \(\mu^{-1}(W_0)\). Thus
it suffices to prove that for every smooth projective integral curve
\(C/\C\) and every morphism \(f:C\to W\) with \(f(z)\in W_0\) for some
\(z\in C(\C)\),
\[
  \deg f^*(K_W+D)\ge0.
\]

Suppose to the contrary that \(\deg f^*(K_W+D)<0\). Spread out the curve
\(C\), the marked point \(z\), the variety \(W\), the morphism \(f\),
the open set \(W_0\) (with its closed complement \(W\setminus W_0\)
and inverse morphism \(\Psi:\Phi(W_0)\to W_0\)), the coordinate maps
\(\Phi_i\), the divisors \(D\) and \(\Phi_i^*(\infty)\), the
effective differences \(MD-\Phi_i^*(\infty)\), and the row equations
for \(\U^q\) over a finitely generated integral \(\Z\)-algebra
\(R\subset\C\). After inverting a nonzero element of \(R\), the
families \(C_R\to\operatorname{Spec} R\) and
\(W_R\to\operatorname{Spec} R\) remain smooth and projective with
geometrically integral fibres of constant dimensions \(1\) and \(w\) and
constant curve genus \(g:=g(C)\), \(z\) defines a section over \(R\)
with \(f(z)\in W_{0,R}\) and \(W_{0,R}\cap D_R=\varnothing\), the
divisors \(D_R\), \(\Phi_i^*(\infty)_R\), and
\(MD_R-\Phi_i^*(\infty)_R\) remain relative effective Cartier
divisors, and \(\Psi\) remains an inverse to \(\Phi\) on \(W_{0,R}\).
Since line-bundle degrees on \(C_R\) are locally constant over
\(\operatorname{Spec} R\), the strict inequality
\(\deg f_s^*(K_{W_s}+D_s)<0\) persists on every fibre.

Choose a closed point \(s\in\operatorname{Spec} R\). Its residue
field \(\kappa(s)\) is a finite field \(\F_Q\) over which all data
are defined, with \(z_s\in C_s(\F_Q)\). Base-changing to the algebraic
closure \(F=\overline{\F}_Q\) and retaining the notation
\(C,W,f,z,D,\Phi,W_0\), we still have \(f(z)\in W_0(F)\),
\(W_0\cap D=\varnothing\), and \(\deg f^*(K_W+D)<0\).

For each integer \(a\ge1\), let \(\mathrm{Fr}_Q:C_s\to C_s\) be the
absolute \(Q\)-power Frobenius morphism over \(\F_Q\), and form
\(f_a:=f\circ(\mathrm{Fr}_{Q,F})^a:C\to W\) by base-changing
\(\mathrm{Fr}_Q^a\) from \(\F_Q\) to \(F\). Because \(z_s\) is
\(\F_Q\)-rational, \(\mathrm{Fr}_Q(z_s)=z_s\), so \(f_a(z)=f(z)\)
for all \(a\ge1\). Moreover, \(\mathrm{Fr}_{Q,F}^a\) is finite flat
of degree \(Q^a\), so pullback degrees multiply by \(Q^a\). The
scheme \(\operatorname{Mor}(C,W;z\mapsto f(z))\) parametrizing
morphisms \(C\to W\) sending \(z\) to \(f(z)\) has tangent space
\(H^0(C,f_a^*T_W(-z))\) and obstruction space
\(H^1(C,f_a^*T_W(-z))\) at \([f_a]\), giving (even for inseparable
maps) the local dimension lower bound
\begin{align*}
  \dim_{[f_a]}\operatorname{Mor}\bigl(C,W;z\mapsto f(z)\bigr)
  &\ge \chi\bigl(C,f_a^*T_W(-z)\bigr) \\
  &= \deg\bigl(f_a^*T_W(-z)\bigr)+w(1-g)
  = -Q^a\deg f^*K_W - gw,
\end{align*}
by Riemann--Roch and deformation theory of morphism schemes
\cite[Theorem~8.14 and \S8.6]{Sch}.

Next, fix the pullback of the pole divisor. Since \(f_a(z)\notin D\),
\(J:=f_a^*D\) is a well-defined effective Cartier divisor on \(C\),
hence a finite closed subscheme of \(C\) of length
\(\deg J=Q^a\deg f^*D\). Let \(\mathcal H\) be a connected
finite-type open neighbourhood of \([f_a]\) inside an irreducible
component of \(\operatorname{Mor}(C,W;z\mapsto f(z))\) of dimension
at least \(-Q^a\deg f^*K_W - gw\), and let
\(\mathrm{ev}:C\times\mathcal H\to W\) be the universal evaluation
morphism. Pull back the canonical defining section \(s_D\in
H^0(W,\OO_W(D))\) to \(\mathcal L:=\mathrm{ev}^*\OO_W(D)|_{J\times\mathcal H}\).
Because the second projection \(p_2:J\times\mathcal H\to\mathcal H\) is
finite and flat of degree \(\deg J\) and \(\mathcal L\) is invertible on
\(J\times\mathcal H\), the pushforward \(p_{2,*}\mathcal L\) is a
locally free sheaf (vector bundle) on \(\mathcal H\) of rank
\(\deg J\) (its fibre over any point \([f']\in\mathcal H\) is
\(H^0(J,(f')^*\OO_W(D)|_J)\), since every line bundle on a finite
scheme over a field is trivial). When \(\deg J=0\), the equality
\((f')^*D=0=J\) holds automatically on \(\mathcal H\) with no
additional equations, and we set \(\mathcal Z:=\mathcal H\). When
\(\deg J\ge1\), the pushforward \(p_{2,*}(\mathrm{ev}^*s_D|_{J\times\mathcal H})\)
is a global section of this rank-\(\deg J\) vector bundle whose zero
locus \(\mathcal Z\subset\mathcal H\) is nonempty (it contains
\([f_a]\)) and imposes at most \(\deg J\) local equations on
\(\mathcal H\).

For every \([f']\in\mathcal Z(F)\), the constraint \(f'(z)=f(z)\notin D\)
ensures that the effective Cartier divisor \((f')^*D\) on \(C\) is
defined, and vanishing of \((f')^*s_D\) on \(J\) gives the closed
subscheme inclusion \(J\subset(f')^*D\). On the connected scheme
\(\mathcal H\), \(\deg(f')^*D=\deg(f')^*\OO_W(D)\) is locally
constant, hence equals \(\deg J\), so the inclusion \(J\subset(f')^*D\)
is an equality \(J=(f')^*D\). By Krull's principal ideal theorem, the
local dimension of \(\mathcal Z\) at \([f_a]\) satisfies
\[
  \dim_{[f_a]}\mathcal Z
  \ge -Q^a\deg f^*K_W - gw - \deg J
  = -Q^a\deg f^*(K_W+D) - gw.
\]
Since \(\deg f^*(K_W+D)<0\), choosing \(a\) sufficiently large makes
this lower bound strictly positive, so \(\mathcal Z(F)\) is infinite.

For every \([f']\in\mathcal Z(F)\), we have
\((f')^*\Phi_i^*(\infty)\le (f')^*(MD)=MJ\) for each \(i\), so every
coordinate \(\Phi_i\circ f'\in F(C)\) belongs to \(H^0(C,\OO_C(MJ))\),
takes the fixed value \(\Phi_i(f(z))\) at \(z\notin\supp(MJ)\), and
satisfies the row equations of \(\U^q\) on the nonempty open set
\((f')^{-1}(W_0)\) containing \(z\), hence in \(F(C)\). Applying
Lemma~\ref{lem:fixed} row by row shows that \(\Phi\circ f'\) can take
only finitely many values as \([f']\) ranges over \(\mathcal Z(F)\).
On the nonempty open subset \((f')^{-1}(W_0)\cap(f'')^{-1}(W_0)\)
containing \(z\), \(\Phi\circ f'=\Phi\circ f''\) implies
\(f'=\Psi\circ\Phi\circ f'=\Psi\circ\Phi\circ f''=f''\), and hence
\(f'=f''\) everywhere on \(C\) since \(C\) is reduced and \(W\) is
separated. This contradicts the infinitude of \(\mathcal Z(F)\).
\end{proof}

\section{Self-marked minimal families and exceptional-set avoidance}\label{sec:marking}

We now address the second geometric barrier: an exceptional locus \(Z\)
from Theorem~\ref{thm:vojta} could trap large tuples of solutions if
the solutions move
along a family of lower-dimensional subvarieties whose coefficients
depend on \(H\). To control such moving relations without losing height
or denominator bounds, we use tuples of rational solutions themselves as
base parameters.

Suppose Theorem~\ref{thm:rows} fails for some \(k\ge1\) and \(A,B>0\).
Since \(\U(\Q)=\{1\}\) for \(k=1\), we must have \(k\ge2\). Failure of
the bound \(H^\varepsilon\) yields some fixed \(\eta_0>0\), a sequence
of scales \(H_\nu\ge2\), and prime sets \(S_\nu\) with
\(\wt(S_\nu)\le B\log H_\nu\) such that
\(\#\A(H_\nu,S_\nu)\ge H_\nu^{\eta_0}\) and
\(\#\A(H_\nu,S_\nu)\to\infty\). By Northcott's property for rational
numbers of bounded height, \(H_\nu\to\infty\). Passing to an infinite
sequence, we suppress the subscript \(\nu\) and write \(S=S_H\) and
\(\A_H=\A(H,S_H)\), with \(\#\A_H\ge H^{\eta_0}\).

Even as \(H\to\infty\), a proper closed subset of an absolute power
\(\U^r\) can contain every \(r\)-tuple drawn from \(\A_H\). For
example, if the rows of \(\A_H\) cluster on a varying affine line whose
equation changes with \(H\), any triple from that line satisfies the
same \(3\times3\) collinearity determinant. Marking the line by two
distinct sampled rows \(b_1,b_2\in\A_H\) turns the varying line into
the fibre over \((b_1,b_2)\) of a \emph{fixed} constructible family,
while automatically retaining the height bound \(A\log H\) and the
denominator prime set \(S_H\) on the base parameters.

\medskip\noindent\textbf{A minimal family.}
Consider any fixed integer \(\ell\ge0\) and any fixed constructible
subsets over \(\Q\),
\[
  B_0\subset \U^\ell,\qquad T\subset B_0\times\U,
\]
with the convention \(\U^0=\operatorname{Spec}\Q\). For \(b\in B_0\),
write \(T_b:=\{t\in\U:(b,t)\in T\}\) for the fibre over \(b\). Call
the triple \((\ell,B_0,T)\) \emph{admissible} if there exist an
infinite subsequence of scales \(H\), a fixed exponent \(\eta>0\), and
tuples of marked rows \(b_H\in B_0(\Q)\cap\A_H^\ell\) along the
subsequence such that
\begin{equation}\label{eq:admissible}
  \#(\A_H\cap T_{b_H})\ge H^\eta.
\end{equation}
The trivial choice \(\ell=0\), \(B_0=\operatorname{Spec}\Q\),
\(T=\U\) is admissible with \(\eta=\eta_0\). Among all admissible
choices \((\ell,B_0,T)\), choose one minimizing lexicographically the
pair of integers
\[
  (d,e):=\Bigl(\max_{b\in B_0(\overline{\Q})}\dim T_b,\ \dim B_0\Bigr),
\]
using geometric fibres and assigning \(\dim\varnothing=-\infty\).
Since \eqref{eq:admissible} forces \(T_{b_H}\ne\varnothing\) and
\(B_0(\Q)\ne\varnothing\), we have \(0\le d\le k-1\) and \(e\ge0\), so
a lexicographic minimum exists.

First observe that \(d\ge1\). Indeed, in any fixed constructible family
\(T\subset B_0\times\U\) whose geometric fibres all have dimension at
most \(0\), the cardinality \(\#T_b(\overline{\Q})\) is uniformly
bounded independently of \(b\). To see this concretely, decompose \(T\)
into finitely many locally closed pieces inside affine space
\(\mathbb A^{k\ell}\times\mathbb A^k\), say
\(T^{(m)}=\{f_1=\cdots=f_s=0,\ g\ne0\}\). Every isolated point of a
fibre \(T^{(m)}_b\) is an isolated point of the closed zero locus
\(\{f_1(b,\cdot)=\cdots=f_s(b,\cdot)=0\}\) in \(\PP^k\), because
\(g\ne0\) is open. Intersecting \(\PP^k\) sequentially with the
hypersurfaces \(\{f_j(b,\cdot)=0\}\) (keeping an irreducible component
unchanged whenever \(f_j(b,\cdot)\) vanishes identically on it, and
otherwise replacing it by the irreducible components of its intersection
with \(\{f_j(b,\cdot)=0\}\)), B\'ezout's theorem bounds the sum of the
degrees of all components at every stage by \(\prod_{j=1}^s\max(1,\deg f_j)\),
uniformly in \(b\). Hence zero-dimensional fibres have uniformly bounded
size, contradicting \eqref{eq:admissible} as \(H\to\infty\).

Next, we refine the minimal choice \((\ell,B_0,T)\) so that \(B_0\) is
smooth and geometrically integral of pure dimension \(e\),
\(T\to B_0\) is smooth of pure relative dimension \(d\), and both are
cut out by a single integral polynomial on the affine closure of \(T\).
By Noetherian induction and generic smoothness in characteristic zero,
we partition \(B_0\) and \(T\) into finitely many locally closed pieces
\((B_\alpha,T_{\alpha,\beta})\) as follows: decompose any locally
closed subset of \(B_0\) into its irreducible components minus their
singular and intersection loci; over each smooth integral piece
\(B'\), partition \(T|_{B'}\) into finitely many locally closed
integral pieces \(Y\); for each \(Y\), let \(Z_Y=\overline{\pi(Y)}\subset B'\)
be the closure of its projection, pass to smooth dense open subsets of
\(Z_Y\) and of \(Y\), and apply generic smoothness in characteristic
zero to obtain a dense open \(Y'\subset Y\) smooth of pure relative
dimension over a dense open \(U'\subset Z_Y\), handling the lower-dimensional
complements by Noetherian induction. Finally, express each smooth piece
\(B_\alpha\subset\U^\ell\subset\mathbb A^{k\ell}\) and
\(T_{\alpha,\beta}\subset\mathbb A^{k(\ell+1)}\) as finite unions of
principal open subsets of their affine Zariski closures
\(\overline{B_\alpha}\) and \(\overline{T_{\alpha,\beta}}\),
incorporating the open conditions defining \(\U^\ell\) and \(\U\) into
the nonvanishing polynomials. Clearing denominators, we obtain finitely
many pairs \((B_\alpha,T_{\alpha,\beta})\), each with \(B_\alpha\)
smooth of pure dimension, \(T_{\alpha,\beta}\to B_\alpha\) smooth of
pure relative dimension, and \(T_{\alpha,\beta}\) cut out inside its
affine closure by a single polynomial \(G_{\alpha,\beta}(b,t)\in\Z[b,t]\)
which factors as \(g_\alpha(b)h_{\alpha,\beta}(b,t)\) with
\(g_\alpha(b)\ne0\) cutting out \(B_\alpha\subset\overline{B_\alpha}\).

Since finitely many such pairs cover \(T\), for every \(H\) on the
admissible subsequence at least one pair carries a fixed positive
fraction of the rows in \eqref{eq:admissible}. Passing to a further
subsequence and slightly decreasing \(\eta>0\) to absorb the fixed
denominator, one pair \((B_\alpha,T_{\alpha,\beta})\) remains
admissible. Neither its base dimension nor its maximum fibre dimension
can exceed those of \((B_0,T)\), so lexicographic minimality forces it
to have fibre dimension \(d\) and base dimension \(e\). Passing to an
irreducible component of \(B_\alpha\) carrying infinitely many \(b_H\)
if needed, we fix this family \((B_0,T)\), polynomial
\(G\in\Z[b,t]\), subsequence, and exponent \(\eta>0\) from now on.

We now prove that tuples from any polynomial-size subset \(C_H\subset\A_H\)
asymptotically avoid every fixed constructible exceptional set of
strictly smaller dimension.

\begin{lemma}\label{lem:escape}
Let \(j\ge0\) be fixed, and let \(R\subset\U^{\ell+j}\) be a fixed
constructible subset over \(\Q\) with \(\dim R<e+jd\). For any fixed
\(\gamma>0\) and any subsets \(C_H\subset\A_H\) along the fixed
subsequence with \(\#C_H\ge H^\gamma\),
\begin{equation}\label{eq:escape}
  \frac{\#\{(t_1,\ldots,t_j)\in C_H^j:(b_H,t_1,\ldots,t_j)\in R\}}
       {(\#C_H)^j} \longrightarrow 0
  \qquad (H\to\infty),
\end{equation}
where each \(t_i\) denotes an entire row in \(\U(\Q)\).
\end{lemma}

\begin{proof}
We proceed by induction on \(j\). When \(j=0\), \(C_H^0\) is a
singleton, and \(\dim R<e\). If \(b_H\in R\) held for infinitely many
\(H\) on the subsequence, then restricting \((B_0,T)\) to
\(B_0':=B_0\cap R\) and \(T':=T\cap(B_0'\times\U)\) would yield an
admissible family with \(\max_b\dim T'_b\le d\) and
\(\dim B_0'\le\dim R<e\), contradicting the lexicographic minimality of
\((d,e)\). Thus \(b_H\notin R\) for all sufficiently large \(H\),
giving \eqref{eq:escape} for \(j=0\).

Now assume \(j\ge1\). Project \(R\subset\U^{\ell+j}\) onto the first
\(\ell+j-1\) rows, and for \(u\in\U^{\ell+j-1}\) write
\(R_u:=\{t\in\U:(u,t)\in R\}\). Define
\[
  P:=\bigl\{u\in\U^{\ell+j-1}:\ \dim R_u\ge d\bigr\}.
\]
Decomposing \(R\) into finitely many locally closed integral pieces
\(R^{(m)}\) gives \(R_u=\bigcup_m R^{(m)}_u\) and
\(P=\bigcup_m \{u:\dim R^{(m)}_u\ge d\}\). By Chevalley's theorem on
images and constructibility of fibre dimension in finite-type
morphisms~\cite[Tags~054K and~05F9]{Stacks}, \(P\) is constructible
over \(\Q\), and the fibre dimension theorem on locally closed integral
pieces gives
\[
  \dim P\le\dim R - d < e+(j-1)d.
\]
By the induction hypothesis applied to \(P\subset\U^{\ell+j-1}\), the
proportion of prefixes \((t_1,\ldots,t_{j-1})\in C_H^{j-1}\) satisfying
\((b_H,t_1,\ldots,t_{j-1})\in P\) tends to \(0\) as \(H\to\infty\).
Allowing every final coordinate \(t_j\in C_H\) multiplies both numerator
and denominator by \(\#C_H\), so prefixes landing in \(P\) contribute
\(o(1)\) to \eqref{eq:escape}.

For prefixes outside \(P\), we claim the uniform bound
\begin{equation}\label{eq:thin}
  \max_{u\in\A_H^{\ell+j-1}\setminus P}\#(\A_H\cap R_u) \le H^{o(1)},
\end{equation}
taking the maximum to be \(0\) if the index set is empty. Indeed, if
\eqref{eq:thin} failed, there would exist a fixed \(\beta>0\) and, on
an infinite sub-subsequence, prefixes
\(u_H\in\A_H^{\ell+j-1}\setminus P\) such that
\(\#(\A_H\cap R_{u_H})\ge H^\beta\). Taking \(\ell':=\ell+j-1\),
\(B_0':=\U^{\ell+j-1}\setminus P\), and \(T':=R\cap(B_0'\times\U)\)
would then define an admissible choice (with marked rows \(u_H\) and
exponent \(\beta\)) whose maximum geometric fibre dimension satisfies
\(\max_{u\in B_0'}\dim R_u\le d-1<d\), contradicting the priority of
\(d\) in minimizing \((d,e)\), regardless of \(\dim B_0'\).

Summing \eqref{eq:thin} over all prefixes
\((t_1,\ldots,t_{j-1})\in C_H^{j-1}\) with \((b_H,t_1,\ldots,t_{j-1})\notin P\)
and dividing by \((\#C_H)^j\) bounds the remaining contribution to
\eqref{eq:escape} by \(H^{o(1)}/\#C_H\le H^{o(1)-\gamma}\to0\).
\end{proof}

Crucially, Lemma~\ref{lem:escape} allows the subset \(C_H\) to be
selected \emph{after} the exceptional set \(R\) is fixed. In
Sections~\ref{sec:diag} and~\ref{sec:prime}, we will fix \(R=Z\)
from Theorem~\ref{thm:vojta} and then choose \(C_H\subset\A_H\cap T_{b_H}\) to be a
single large residue class modulo a prime \(p\notin S_H\).

\section{Height of the relative small diagonal}\label{sec:diag}

For an integer \(r\ge2\) to be chosen shortly, form the \(r\)-fold
relative fibre power over \(B_0\) and its relative small diagonal:
\[
  W^\circ:=\underbrace{T\times_{B_0}\cdots\times_{B_0}T}_{r\text{ factors}},
  \qquad
  \Delta^\circ:=\bigl\{(b,t_1,\ldots,t_r)\in W^\circ:\ t_1=\cdots=t_r\bigr\}.
\]
Because \(B_0\) is smooth over \(\Q\) of pure dimension \(e\) and
\(T\to B_0\) is smooth (and separated, as \(T\subset B_0\times\mathbb A^k\))
of pure relative dimension \(d\ge1\), \(W^\circ\) is smooth over \(\Q\)
of pure dimension \(e+rd\), while \(\Delta^\circ\cong T\) is a smooth
closed subvariety of \(W^\circ\) of pure dimension \(e+d\) and pure
codimension
\[
  c:=(r-1)d.
\]
Set \(\theta:=\eta/(2k)\) and fix \(r\) large enough that
\begin{equation}\label{eq:r}
  \theta=\frac{\eta}{2k},\qquad (c-1)\theta > B+2.
\end{equation}
Since \(B>0\) and \(\theta>0\), \eqref{eq:r} automatically forces
\(c\ge2\) and \(r\ge2\). The relative small diagonal \(\Delta^\circ\)
generalizes the pairwise diagonal used in height-repulsion arguments
such as McKinnon~\cite[Theorem~3.1]{McK11}; increasing \(r\) gives
discrepancy \(c-1=(r-1)d-1\) that will overwhelm the \(r\)-independent
weight \(\wt(S_H)\le B\log H\). Figure~\ref{fig:mechanism} summarizes
the geometric setup constructed in this section and its interaction
with the congruence clustering of Section~\ref{sec:prime}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,>=Stealth]
\begin{scope}[shift={(0,0)}]
\node[ink,font=\small\bfseries] at (3.25,5.12) {Self-marked fibre power $W^\circ\to B_0$};
\draw[ink,thick,fill=mist!45,rounded corners=4pt] (-.08,3.96) rectangle (6.58,4.66);
\node[ink,font=\scriptsize,align=center] at (3.25,4.31)
  {Exceptional locus $Z\subsetneq W^\circ$ ($\dim Z<e+rd$)};
\draw[ink,thick] (.35,1.05)--(5.75,1.05) node[right,ink] {$B_0$};
\fill[jade] (2.05,1.05) circle (2.4pt);
\node[below,jade,font=\scriptsize] at (2.05,0.96) {$b_H\in B_0(\Q)\cap\A_H^\ell$};
\draw[ink,thick] (2.05,1.05)--(2.05,3.72);
\draw[jade,fill=mist,thick] (1.45,1.72) rectangle (2.65,3.36);
\node[jade,anchor=west] at (2.78,2.76) {$C_H\subset \A_H\cap T_{b_H}$};
\node[slate,anchor=west,font=\scriptsize] at (2.78,2.32) {(one class mod $p\notin S_H$)};
\fill[rust] (1.78,2.96) circle (2.2pt);
\node[left,rust] at (1.70,2.98) {$P$};
\fill[ink] (1.78,2.04) circle (2.2pt);
\node[left,ink] at (1.70,2.04) {$P_\Delta$};
\draw[->,rust,dashed] (1.78,2.89)--(1.78,2.13);
\node[slate,font=\scriptsize] at (3.25,0.18) {$P=(b_H,t_1,\ldots,t_r)\notin Z$,\quad $\bar P_p=(\bar P_\Delta)_p\in\Delta^\circ(\F_p)$};
\end{scope}

\begin{scope}[shift={(7.55,0)}]
\node[ink,font=\small\bfseries] at (3.85,5.12) {Blow-up $\pi:W'\to W$ on component $V$};
\draw[ink,thick,rounded corners=5pt] (.15,2.80) rectangle (7.55,4.66);
\node[ink,anchor=north west] at (.28,4.54) {$W'$};
\draw[jade,very thick] (1.82,2.98)--(1.82,4.46);
\node[jade,anchor=west,font=\scriptsize] at (1.92,4.24) {$E$ (coeff.\ $c-1$)};
\fill[jade] (1.82,3.30) circle (2.4pt);
\node[jade,anchor=west,font=\scriptsize] at (1.92,3.30) {$\bar P'_p\in E(\F_p)$};
\fill[rust] (0.95,3.70) circle (2.2pt);
\node[left,rust] at (0.89,3.70) {$P'$};
\draw[->,rust,dotted,thick] (1.02,3.67)--(1.74,3.33);
\draw[rust,very thick] (6.80,2.98)--(6.80,4.46);
\draw[rust,very thick] (5.75,3.62)--(7.32,3.62);
\node[rust,anchor=east,font=\scriptsize] at (6.70,4.24) {$D'=(\pi^*D)_{\mathrm{red}}$};
\node[slate,font=\scriptsize] at (5.05,3.12) {$E\not\subset D'$};

\draw[->,ink,thick] (3.85,2.75)--(3.85,2.20) node[midway,right,ink] {$\pi$};

\draw[ink,thick,rounded corners=5pt] (.15,.58) rectangle (7.55,2.14);
\node[ink,anchor=north west] at (.28,2.04) {$W$};
\fill[mist!55] (.85,.74) rectangle (4.85,1.98);
\draw[ink!45,dashed] (.85,.74) rectangle (4.85,1.98);
\node[ink] at (1.20,1.76) {$V$};
\draw[jade,very thick] (1.82,.88)--(1.82,1.66);
\node[jade,anchor=west] at (1.92,1.26) {$V\cap\Delta^\circ$};
\draw[rust,very thick] (6.45,.76)--(6.45,1.96);
\node[rust,anchor=west] at (6.58,1.35) {$D$};
\node[slate,font=\scriptsize] at (3.85,0.18) {$h_E(P')\ge\log p-O(1)$ vs.\ $N^{(1)}(D',P')\le\wt(S_H)+O(1)$};
\end{scope}
\end{tikzpicture}
\caption{\label{fig:mechanism}Schematic of the relative diagonal blow-up.
Left: a congruence class \(C_H\) in the minimal fibre \(T_{b_H}\)
contains a tuple \(P\notin Z\) sharing its mod-\(p\) reduction with a
rational diagonal point \(P_\Delta\), forcing both onto the same
\(\Q\)-component \(V\). Right: over \(V\), the exceptional divisor
\(E\) of \(\pi:W'\to W\) avoids the pole-only boundary \(D'\), so
\(P'\) acquires height \(\ge\log p-O(1)\) along \(E\) while \(D'\)
records each prime of \(S_H\) only once.}
\end{figure}

\medskip\noindent\textbf{Components and compactification.}
Because \(W^\circ\) is smooth over \(\Q\), its \(\Q\)-irreducible
components are pairwise disjoint, smooth, and both open and closed in
\(W^\circ\). Any such component \(V\) containing a rational point is
geometrically integral: indeed, the irreducible components of
\(V_{\overline{\Q}}\) are pairwise disjoint (by smoothness), the unique
geometric component containing the rational point is fixed by
\(\operatorname{Gal}(\overline{\Q}/\Q)\), and Galois acts transitively
on the geometric components of an irreducible variety over \(\Q\).

Fix once and for all each \(\Q\)-irreducible component \(V\) of
\(W^\circ\) that contains a rational point and meets \(\Delta^\circ\);
we will verify in Section~\ref{sec:prime} that our selected tuple \(P\)
necessarily lies on one of these finitely many components. Embed
\(V\subset\U^{\ell+r}\subset(\PP^1)^{k(\ell+r)}\), take its Zariski
closure \(\overline V\subset(\PP^1)^{k(\ell+r)}\) over \(\Q\), and
apply Hironaka's resolution of singularities in characteristic zero to
obtain a smooth projective geometrically integral variety \(W/\Q\)
together with a projective birational morphism \(W\to\overline V\) that is
an isomorphism over \(V\), such that the reduced inverse image \(D\) of
the union of all coordinate pole hyperplanes \(\{\Phi_i=\infty\}\)
(\(1\le i\le k(\ell+r)\)) is a simple normal crossings divisor on \(W\)
over \(\Q\). (Notice that \(V\cap D=\varnothing\) since all coordinates
on \(\U\) are finite.) Each component of \(D\) is smooth over \(\Q\),
so \(D_{\C}\) remains a reduced simple normal crossings divisor on
\(W_{\C}\). Since every marked row in \(b_H\) and every fibre row lies
in \(\U\), Proposition~\ref{prop:pe} applied to \(W_{\C}\) with
\(q=\ell+r\) shows that \(K_W+D\) is pseudo-effective over \(\C\).

Next, blow up the Zariski closure \(\overline{V\cap\Delta^\circ}\) in
\(W\) (equipped with its reduced closed subscheme structure), and apply
Hironaka's embedded log resolution over \(\Q\) away from \(V\) so as to
obtain a smooth projective geometrically integral variety \(W'/\Q\) and a
projective birational morphism \(\pi:W'\to W\) such that:
\begin{enumerate}
\item over \(V\), \(\pi^{-1}(V)\to V\) is the ordinary blow-up of the
smooth codimension-\(c\) closed subvariety \(V\cap\Delta^\circ\), and
\item \(D':=(\pi^*D)_{\mathrm{red}}\) is a simple normal crossings
divisor on \(W'\) over \(\Q\).
\end{enumerate}
This is possible because \(V\cap\Delta^\circ\) is smooth over \(\Q\) of
pure codimension \(c\) in \(V\) and disjoint from \(D\), so the
ordinary blow-up of \(V\cap\Delta^\circ\) over \(V\) is already smooth
and disjoint from \(\pi^{-1}(D)\). Let \(E\) be the strict transform of
the exceptional divisor over \(V\), that is, the Zariski closure in
\(W'\) (with reduced structure) of the exceptional divisor \(E_V\) of
\(\pi^{-1}(V)\to V\). Since \(c\ge2\), \(E\) is \(\pi\)-exceptional.
Moreover, every irreducible component of \(E\) meets \(\pi^{-1}(V)\) in
a dense open subset contained in \(E_V\), which is disjoint from
\(\pi^{-1}(D)\); hence no irreducible component of \(E\) is contained in
\(D'\).

\medskip\noindent\textbf{The discrepancy along the diagonal.}
We claim that for compatible canonical divisors on \(W'\) and \(W\),
\begin{equation}\label{eq:disc}
  K_{W'}+D' \ge \pi^*(K_W+D) + (c-1)E,
\end{equation}
meaning that the difference is an effective divisor on \(W'\).
Let \(F\) be any prime divisor on \(W'\). If \(F\) dominates a prime
divisor on \(W\), its coefficient on both sides of \eqref{eq:disc} is
equal (\(1\) if \(\pi(F)\subset D\), and \(0\) otherwise). If \(F\) is
a component of \(E\), then \(\pi(F)\) meets \(V\); choosing local
regular parameters \(x_1,\ldots,x_c\) on \(V\) defining
\(V\cap\Delta^\circ\) together with local coordinates along
\(V\cap\Delta^\circ\), on the blow-up chart \(x_i=x_1y_i\)
(\(2\le i\le c\)) we have
\[
  dx_1\wedge\cdots\wedge dx_c
  = x_1^{c-1}\,dx_1\wedge dy_2\wedge\cdots\wedge dy_c,
\]
so \(F\) appears with multiplicity \(c-1\) in \(K_{W'}-\pi^*K_W\) and
does not lie in \(D'\) or \(\pi^{-1}(D)\), giving equality along \(F\).

Finally, suppose \(F\) is any other \(\pi\)-exceptional prime divisor
(so \(\pi(F)\subset W\setminus V\)). Around the image point
\(w=\pi(\eta_F)\in W\), choose regular parameters
\(u_1,\ldots,u_m,z_{m+1},\ldots,z_n\) (\(n=\dim W\)) such that \(D\)
is defined near \(w\) by \(u_1\cdots u_m=0\) (\(0\le m\le n\)). A
local generator of \(\OO_W(K_W+D)\) near \(w\) is
\[
  \omega=\frac{du_1}{u_1}\wedge\cdots\wedge\frac{du_m}{u_m}
         \wedge dz_{m+1}\wedge\cdots\wedge dz_n.
\]
In the discrete valuation ring \(\OO_{W',\eta_F}\) with uniformizer
\(v\), write \(\pi^*u_i=v^{a_i}w_i\) with \(a_i\in\Z_{\ge0}\) and
\(w_i\in\OO_{W',\eta_F}^\times\). Then
\[
  \pi^*\!\left(\frac{du_i}{u_i}\right)=a_i\frac{dv}{v}+\frac{dw_i}{w_i},
\]
where \(dw_i/w_i\) and \(d(\pi^*z_j)\) are regular at \(\eta_F\).
When we expand \(\pi^*\omega\), every wedge term involving two or more
polar factors \(a_i\,dv/v\) vanishes because \((dv/v)\wedge(dv/v)=0\).
Hence \(\pi^*\omega\) has at most a simple pole along \(F\), and any
pole requires at least one \(a_i\ge1\), which forces
\(\pi(F)\subset\supp D\) and hence \(F\subset D'\). In either case
(\(F\not\subset D'\) with \(\ord_F(\pi^*\omega)\ge0\), or
\(F\subset D'\) with \(\ord_F(\pi^*\omega)\ge-1\)), the coefficient
of \(F\) in \(K_{W'}+D'-\pi^*(K_W+D)\) is nonnegative. This proves
\eqref{eq:disc} globally.

\medskip\noindent\textbf{Contact with the pole boundary.}
For any rational point \(P\in V(\Q)\setminus\Delta^\circ\), write
\(P'\in W'(\Q)\) for its unique lift under \(\pi\) (since \(\pi\) is
an isomorphism over \(V\setminus\Delta^\circ\)). Note that
\(P'\notin\supp D'\cup\supp E\). Suppose all \(\ell+r\) rows of \(P\)
belong to \(\A_H\). We claim that
\begin{equation}\label{eq:once}
  N^{(1)}(D',P')\le\wt(S_H)+O(1),
\end{equation}
where the \(O(1)\) constant depends on the fixed geometric models but
not on \(H\) or \(S_H\). Indeed, by definition
\(D'=(\pi^*D)_{\mathrm{red}}\) is the union of the supports of the
inverse images of \(\infty\) under the \(k(\ell+r)\) coordinate maps on
\(W'\). Spreading out the morphisms \(\Phi_i\circ\pi:W'\to\PP^1\) and
the boundary \(D'\) over \(\Z[1/M_0]\) and clearing denominators in the
inclusions of radical ideals on finitely many affine charts, this
equality of closed sets persists modulo every prime \(p\nmid M_0\).
Consequently, for \(p\nmid M_0\), the mod-\(p\) reduction \(\bar P'_p\)
meets \(D'\) if and only if at least one coordinate of \(P\) has a pole
at \(p\), i.e., \(v_p(t_{s,i})<0\) for some row and coordinate. All
such primes belong to \(S_H\), and each contributes \(\log p\) to
\(N^{(1)}(D',P')\) at most once. Because \(E\) was excluded from
\(D'\), diagonal collisions at primes outside \(S_H\) make no
contribution to \(N^{(1)}(D',P')\).

\medskip\noindent\textbf{Height comparison outside a fixed closed set.}
Let \(L\) be the pullback to \(W\) of \(\OO(1,\ldots,1)\) on
\((\PP^1)^{k(\ell+r)}\). Since \(W\to\overline V\subset(\PP^1)^{k(\ell+r)}\)
is birational onto its image and \(\OO(1,\ldots,1)\) is very ample,
\(L\) is big on \(W\), and hence \(\pi^*L\) is big on \(W'\).
Moreover, for any rational \(\alpha>0\), the \(\Q\)-divisor class
\(K_W+D+\alpha L\) is big over \(\C\) because big classes form the
interior of the pseudo-effective cone and \(K_W+D\) is
pseudo-effective over \(\C\) by Proposition~\ref{prop:pe}. Passing to
a sufficiently divisible positive integer multiple \(m_0\), the global
section space \(H^0(W_{\C},\OO(m_0(K_W+D+\alpha L)))\) is nonzero, and
flat base change \(\Q\hookrightarrow\C\) yields a nonzero global
section defined over \(\Q\).

Recall that for any effective Cartier divisor \(\Delta\) on a smooth
projective variety over \(\Q\), a Weil height \(h_\Delta\) is bounded
below by \(-O(1)\) off \(\supp\Delta\): on a projective model over
\(\Z[1/M_0]\), the local height contributions at good primes
\(p\nmid M_0\) are nonnegative, while the finitely many remaining local
terms (archimedean and bad finite places) are bounded below by
compactness. Applying this to the zero divisor of our nonzero section
of \(m_0(K_W+D+\alpha L)\) gives
\[
  h_{K_W+D}(P)\ge -\alpha h_L(P)-O(1)
\]
outside the section zero set on \(W\).

Now apply Theorem~\ref{thm:vojta} on \(W'\) with boundary \(D'\), big line
bundle \(\pi^*L\), and the same rational \(\alpha>0\). Writing
\(\Delta_{\mathrm{diff}}\ge0\) for the effective difference in
\eqref{eq:disc}, additivity and functoriality of Weil heights yield,
for all \(P'\in W'(\Q)\) outside the exceptional set of Theorem~\ref{thm:vojta}, the
inverse image of the section zero set, \(\supp\Delta_{\mathrm{diff}}\),
and \(\pi^{-1}(\overline{V\cap\Delta^\circ})\),
\begin{align*}
  (c-1)h_E(P')
  &\le h_{K_{W'}+D'}(P') - h_{K_W+D}(P) + O(1) \\
  &\le N^{(1)}(D',P') + \alpha h_{\pi^*L}(P') + \alpha h_L(P) + O(1) \\
  &= N^{(1)}(D',P') + 2\alpha h_L(P) + O(1),
\end{align*}
where \(P=\pi(P')\). For every \(P\in V(\Q)\) whose \(\ell+r\) rows
belong to \(\A_H\), the coordinate height bound gives
\(h_L(P)\le Ak(\ell+r)\log H+O(1)\). Fix a rational \(\alpha>0\) such
that \(2\alpha Ak(\ell+r)<1\). Combining \eqref{eq:once} with the
preceding inequality and \(\wt(S_H)\le B\log H\) produces
\begin{equation}\label{eq:upperfinal}
  (c-1)h_E(P')\le (B+1)\log H + O(1).
\end{equation}

Let \(Y'_V\subsetneq W'\) be the union of the four proper closed
subsets of \(W'\) excluded above (replacing any geometric exceptional
set by the finite union of its Galois conjugates if needed, so \(Y'_V\)
is defined over \(\Q\)). Since \(\pi:W'\to W\) is proper and
birational, \(\pi(Y'_V)\subsetneq W\) is a proper closed subset of
\(W\). Intersecting \(\pi(Y'_V)\) with \(V\) gives a proper closed
subset \(Z_V\subsetneq V\) containing \(V\cap\Delta^\circ\) such that
any \(P\in V(\Q)\setminus Z_V\) lies off \(\Delta^\circ\) and lifts
uniquely to \(P'\in W'(\Q)\setminus Y'_V\). Taking the union of
\(Z_V\) over the finitely many components \(V\) treated above and
adjoining all of \(\Delta^\circ\), we obtain a closed subset
\(Z\subset W^\circ\) over \(\Q\) (constructible in \(\U^{\ell+r}\))
satisfying
\[
  \dim Z < e+rd.
\]
The entire geometric setup---the integer \(r\), the rational \(\alpha\),
all compactifications and blow-ups, and the exceptional locus \(Z\)---is
now completely fixed, independently of \(H\) and \(S_H\).

\section{Congruence clustering and completion of the proof}\label{sec:prime}

We now show that for sufficiently large \(H\), a single good prime
\(p\notin S_H\) of size \(\asymp H^\theta\) forces many rows in
\(\A_H\cap T_{b_H}\) into a single residue class modulo \(p\), while
Lemma~\ref{lem:escape} guarantees a tuple in that class escaping \(Z\).
Figure~\ref{fig:example} illustrates the local mechanism at \(p=3\) for
three two-term expansions of \(1/10\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\node[ink,font=\footnotesize\bfseries] at (2.05,2.45) {Three normalized rows};
\node[ink,font=\footnotesize] at (1.03,1.91) {$(t_1,t_2)$};
\node[rust,font=\footnotesize] at (3.42,1.91) {pole primes};
\draw[ink!45] (-.15,1.64)--(4.39,1.64);
\foreach \y/\row in {1.24/{(11/10,11)},.58/{(7/5,7/2)},-.08/{(2,2)}} {
  \node at (1.02,\y) {$\row$};
}
\node[rust] at (3.42,1.24) {$\{2,5\}$};
\node[rust] at (3.42,.58) {$\{2,5\}$};
\node[rust] at (3.42,-.08) {$\varnothing$};
\draw[ink!45] (-.15,-.42)--(4.39,-.42);
\node[rust] at (2.12,-.83) {$\log 2+\log 5$};

\begin{scope}[shift={(7.12,.56)}]
\node[ink,font=\footnotesize\bfseries] at (0,1.89) {Normal plane over $\F_3$};
\foreach \i in {-1,0,1} {
  \draw[ink!23] (-.8,.75*\i)--(.8,.75*\i);
  \draw[ink!23] (.75*\i,-.8)--(.75*\i,.8);
  \foreach \j in {-1,0,1} \fill[ink!55] (.75*\i,.75*\j) circle (1.65pt);
}
\fill[jade] (0,0) circle (3pt);
\draw[jade,semithick] (0,0) circle (5pt);
\node[ink] at (1.08,-.12) {$X$};
\node[ink] at (0,1.17) {$Y$};
\node[jade] at (0,-1.39) {$(X,Y)=(0,0)$};
\end{scope}

\draw[->,ink] (4.57,.56)--(5.96,.56)
  node[midway,above,font=\footnotesize] {mod $3$};

\begin{scope}[shift={(11.92,.56)}]
\node[ink,font=\footnotesize\bfseries] at (0,1.89) {Exceptional fibre};
\draw[ink!30,thick] (0,-.91)--(0,1.1);
\foreach \y/\lab in {1.06/{0:1},.45/{1:1},-.77/{1:-1}}{
  \fill[ink] (0,\y) circle (1.8pt);
  \node[anchor=west,ink] at (.1,\y) {$[\lab]$};
}
\fill[jade] (0,-.16) circle (3pt);
\node[anchor=west,jade] at (.1,-.16) {$[1:0]$};
\node[jade] at (.36,-1.39) {$h_{E,3}=\log 3$};
\end{scope}

\draw[->,jade,thick] (11.78,.40)--(8.5,.56)
  node[midway,above,sloped,font=\footnotesize] {blow-down};
\end{tikzpicture}
\caption{\label{fig:example}Three expansions of \(1/10\) with \(k=2\)
and \(r=3\). Each row \(t=(t_1,t_2)\) is the denominator pair divided by
\(10\); the pole primes are counted once in their union. Modulo \(3\),
all three rows reduce to \((2,2)\in U_2(\F_3)\). Using the first
coordinate \(u=t_1\) as a local parameter on \(U_2\), the normal
coordinates of the triple are \((X,Y)=(u_2-u_1,u_3-u_1)=(3/10,9/10)\).
On the blow-up chart \((X,Y/X)\) we have \(Y/X=3\equiv0\pmod3\), so
the lift meets \(E\) (cut out by \(X=0\)) at \([1:0]\in\PP^1(\F_3)\)
with order one, contributing \(h_{E,3}=\log3\).}
\end{figure}

Spread out the fixed family \((B_0,T)\), its affine closures
\(\overline{B_0},\overline T\), the relative power \(W^\circ\), the
open-and-closed component decomposition \(W^\circ=\bigsqcup V_i\), the
relative diagonal \(\Delta^\circ\), the compactifications \(W,W'\),
the divisor \(E\), and the polynomial \(G=g(b)h(b,t)\in\Z[b,t]\) over
\(\Z[1/M_0]\) for a sufficiently divisible fixed integer \(M_0\ge1\).
Enlarging \(M_0\) if necessary, over \(\Z[1/M_0]\):
\begin{enumerate}
\item \(\mathcal T=\{G\ne0\}\subset\overline{\mathcal T}\) and
\(\mathcal B_0=\{g\ne0\}\subset\overline{\mathcal B_0}\), with
\(\mathcal T\to\mathcal B_0\) smooth and \(\mathcal T\subset\mathcal B_0\times\mathcal U_k\);
\item the components \(\mathcal V_i\) remain pairwise disjoint open and
closed pieces covering \(\mathcal W^\circ\);
\item for every component \(V\) treated in Section~\ref{sec:diag},
\(\pi^{-1}(\mathcal V)\to\mathcal V\) remains the ordinary blow-up
along the smooth closed subscheme \(\mathcal V\cap\Delta^\circ\), with
exceptional divisor \(\mathcal E|_{\pi^{-1}(\mathcal V)}\), and the
local model height contribution of \(E\) at every prime \(p\nmid M_0\)
is nonnegative and at least \(\log p\) whenever \(\bar P'_p\in\mathcal E(\F_p)\).
\end{enumerate}

\medskip\noindent\textbf{Selecting a good prime and a large congruence class.}
For every row \(t\in\A_H\cap T_{b_H}\), the rational number
\(G(b_H,t)\) is nonzero (since \((b_H,t)\in T(\Q)\)) and satisfies
\(h(G(b_H,t))\le C_1\log H\) for some fixed \(C_1>0\) depending only on
\(G\), \(A\), \(k\), and \(\ell\) (using \(H\ge2\)). Consequently, at
most \(N_1:=\lfloor 2C_1/\theta\rfloor\) primes \(p\ge H^\theta\) can
divide the reduced numerator or denominator of \(G(b_H,t)\) (since the
product of \(s\) such primes divides either the numerator or the
denominator and hence is at most \(H^{C_1}\), or at most \(H^{2C_1}\)
for numerator and denominator combined; in fact for \(p\notin S_H\),
\(G(b_H,t)\) is already \(p\)-integral because \(G\in\Z[b,t]\)).
Likewise, \(\wt(S_H)\le B\log H\) implies that at most
\(N_2:=\lfloor B/\theta\rfloor\) primes \(p\ge H^\theta\) belong to
\(S_H\).

Fix an integer \(M\ge 2N_1+N_2+1\). For sufficiently large \(H\) (so
that \(H^\theta>M_0\)), Bertrand's postulate provides a prime in each
dyadic interval \((2^j H^\theta, 2^{j+1} H^\theta]\) for
\(0\le j<M\). None of these \(M\) primes divides \(M_0\), and at least
\(M-N_2\ge 2N_1+1\) of them avoid \(S_H\). Since each row
\(t\in\A_H\cap T_{b_H}\) excludes at most \(N_1\) of these remaining
primes, averaging over the primes not in \(S_H\) produces a single
prime \(p\notin S_H\) with
\[
  H^\theta < p \le 2^M H^\theta
\]
such that at least half of the rows \(t\in\A_H\cap T_{b_H}\) satisfy
\(v_p(G(b_H,t))=0\) (i.e., \(G(b_H,t)\not\equiv0\pmod p\)). Because
\(b_H\in\A_H^\ell\), \(t\in\A_H\), and \(p\notin S_H\), all
coordinates of \(b_H\) and \(t\) are \(p\)-integral; hence
\((b_H,t)\in\mathcal T(\Z_p)\) and \(b_H\in\mathcal B_0(\Z_p)\).

The reduction of each such good row modulo \(p\) lies in \(\F_p^k\),
so there are at most \(p^k\) residue classes modulo \(p\). By
\eqref{eq:admissible} and the pigeonhole principle, some residue class
yields a subset \(C_H\subset\A_H\cap T_{b_H}\) of rows with good
reduction at \(p\) satisfying
\begin{equation}\label{eq:CH}
  \#C_H \ge \frac{H^\eta}{2p^k}
        \ge \frac{H^\eta}{2\cdot 2^{Mk}H^{k\theta}}
        = 2^{-Mk-1} H^{\eta/2},
\end{equation}
using \(\theta=\eta/(2k)\) from \eqref{eq:r}. Note that \(2^{-Mk-1}\)
is independent of \(H\) and \(S_H\).

\medskip\noindent\textbf{Avoidance over \(\Q\) and collision modulo \(p\).}
For large \(H\), \eqref{eq:CH} implies \(\#C_H\ge H^{\eta/3}\). Apply
Lemma~\ref{lem:escape} with \(j=r\), \(R=Z\) (from Section~\ref{sec:diag}),
and \(\gamma=\eta/3\). Since \(\dim Z<e+rd\) and \(C_H\subset\A_H\),
for all sufficiently large \(H\) on our subsequence there exists a tuple
\[
  P=(b_H,t_1,\ldots,t_r)\in \{b_H\}\times C_H^r \qquad\text{with }P\notin Z.
\]
Let \(P_\Delta:=(b_H,t_1,\ldots,t_1)\in\Delta^\circ(\Q)\). Both \(P\)
and \(P_\Delta\) extend to \(\mathcal W^\circ(\Z_p)\), and because
\(t_1,\ldots,t_r\in C_H\) lie in a single residue class modulo \(p\),
their mod-\(p\) reductions agree:
\[
  \bar P_p = (\bar P_\Delta)_p \in (\mathcal W^\circ\cap\Delta^\circ)(\F_p).
\]
Since the \(\Q\)-irreducible components of \(W^\circ\) remain disjoint
open and closed subschemes \(\mathcal V_i\) of \(\mathcal W^\circ\)
over \(\Z_p\), the equality \(\bar P_p=(\bar P_\Delta)_p\) forces
\(P\) and \(P_\Delta\) to belong to the \emph{same} \(\Q\)-irreducible
component \(V\) of \(W^\circ\). In particular, \(V\) contains the
rational point \(P_\Delta\in V(\Q)\cap\Delta^\circ(\Q)\), so \(V\) is
one of the components treated in Section~\ref{sec:diag}. (Notice that
this component-matching argument requires no geometric irreducibility of
the fibres of \(T\to B_0\).)

Because \(P\notin Z\), we have \(P\notin\Delta^\circ\) over \(\Q\),
and \(P\) lifts uniquely to \(P'\in W'(\Q)\setminus Y'_V\) satisfying
\eqref{eq:upperfinal}. By properness of \(\pi\) (or of \(W'\)), \(P'\)
extends uniquely to a \(\Z_p\)-point of \(\mathcal W'\). Since
\(\pi(\bar P'_p)=\bar P_p\in\mathcal V(\F_p)\), \(P'\) lies in
\(\pi^{-1}(\mathcal V)(\Z_p)\), where \(\pi\) is the ordinary blow-up
of \(\mathcal V\cap\Delta^\circ\). Because \(\bar P_p\in(\mathcal V\cap\Delta^\circ)(\F_p)\),
its reduction \(\bar P'_p\) must lie on the exceptional divisor
\(\mathcal E(\F_p)\).

Finally, in the model Weil height \(h_E(P')\) (well-defined since
\(P'\notin\supp E\)), the prime \(p\nmid M_0\) contributes at least
\(\log p\), all other good finite primes \(q\nmid M_0\) contribute at
least \(0\) (since \(E\) is effective), and the finitely many primes
dividing \(M_0\) together with the archimedean place contribute at least
\(-O(1)\) by compactness. Therefore
\[
  h_E(P')\ge \log p - O(1) \ge \theta\log H - O(1).
\]
Substituting this lower bound into \eqref{eq:upperfinal} yields
\[
  (c-1)\theta\log H \le (B+1)\log H + O(1),
\]
contradicting \((c-1)\theta>B+2\) in \eqref{eq:r} for large \(H\).
This contradiction establishes Theorem~\ref{thm:rows}, and hence
Theorem~\ref{thm:main}. \hfill\(\square\)

\section{Fixed-tail truncation and scale obstructions}\label{sec:limits}

We now prove Corollary~\ref{cor:tail}, noting that the deduction
requires no uniformity in \(k\) of the implied constants in
Theorem~\ref{thm:main}, and then examine the obstructions preventing our
methods from reaching sharper scales in either \(N\) or \(k\).

Define the shifted Sylvester sequence recursively by
\(u_0=1\) and \(u_{j+1}=u_j(u_j+1)\) for \(j\ge0\). For completeness,
we include a self-contained proof of the classical greedy remainder
lower bound of Curtiss~\cite{Cur22}, following the integral argument of
Soundararajan~\cite{Sou05}.

\begin{lemma}\label{lem:greedy}
Suppose \(1\le x_1\le\cdots\le x_k\) are positive integers satisfying
\(\sum_{i=1}^k 1/x_i = 1\). Then for every \(0\le j<k\),
\begin{equation}\label{eq:greedy}
  1 - \sum_{i=1}^j \frac{1}{x_i} \ge \frac{1}{u_j},
\end{equation}
and consequently \(x_i\le (k-i+1)u_{i-1}\) for \(1\le i\le k\).
\end{lemma}

\begin{proof}
For \(j=0\), both sides equal \(1\). Suppose \eqref{eq:greedy} fails
for some \(1\le j<k\), and take \(j\) to be the smallest such index.
Put \(a_i:=1/x_i\) and \(b_i:=1/(u_{i-1}+1)\) for \(1\le i\le j\).
Since \(\sum_{i=1}^j a_i < 1\) has denominator dividing
\(\prod_{i=1}^j x_i\), clearing denominators in the positive remainder
\(1-\sum_{i=1}^j a_i\) yields
\[
  \sum_{i=1}^j a_i + \prod_{i=1}^j a_i \le 1.
\]
On the other hand, using \(1/(u_{i-1}+1)=1/u_{i-1}-1/u_i=u_{i-1}/u_i\),
telescoping gives
\[
  \sum_{i=1}^j b_i = 1 - \frac{1}{u_j}, \qquad
  \prod_{i=1}^j b_i = \frac{1}{u_j}, \qquad
  \sum_{i=1}^j b_i + \prod_{i=1}^j b_i = 1.
\]
By assumption, \(\sum_{i=1}^j a_i > \sum_{i=1}^j b_i\), and hence
\(\prod_{i=1}^j a_i < \prod_{i=1}^j b_i\). Since \(j\) is minimal,
\(\sum_{i=1}^s a_i \le \sum_{i=1}^s b_i\) for every \(0\le s<j\), so
subtracting gives \(\sum_{s<i\le j} a_i > \sum_{s<i\le j} b_i\) for
all \(0\le s<j\). Because both \((a_i)\) and \((b_i)\) are
nonincreasing, for every \(v>0\) we have
\[
  \sum_{i=1}^j \min(a_i,v)
  = \min_{0\le s\le j}\Bigl(sv + \sum_{s<i\le j} a_i\Bigr)
  \ge \min_{0\le s\le j}\Bigl(sv + \sum_{s<i\le j} b_i\Bigr)
  = \sum_{i=1}^j \min(b_i,v).
\]
Integrating against \(dv/v^2\) over \((0,\infty)\) and using the
elementary identity
\[
  \int_0^\infty \frac{\min(x,v)-\min(y,v)}{v^2}\,dv = \log(x/y)
  \qquad (x,y>0)
\]
gives \(\sum_{i=1}^j \log a_i \ge \sum_{i=1}^j \log b_i\), i.e.,
\(\prod_{i=1}^j a_i \ge \prod_{i=1}^j b_i\), a contradiction. This
proves \eqref{eq:greedy}. Finally, for \(1\le i\le k\), applying
\eqref{eq:greedy} with \(j=i-1\) gives
\[
  \frac{1}{u_{i-1}} \le 1 - \sum_{m=1}^{i-1}\frac{1}{x_m}
  = \sum_{m=i}^k \frac{1}{x_m} \le \frac{k-i+1}{x_i},
\]
whence \(x_i\le (k-i+1)u_{i-1}\).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,>=Stealth]
\draw[ink,thick,fill=mist!50,rounded corners=3pt] (0,1.2) rectangle (7.4,2.1);
\draw[ink,thick,fill=sand,rounded corners=3pt] (7.4,1.2) rectangle (13.6,2.1);
\draw[jade,very thick] (7.4,0.95)--(7.4,2.35);
\node[jade,above] at (7.4,2.38) {cut at $k-s$ ($s\ge1$ fixed)};
\node[ink,font=\footnotesize\bfseries] at (3.7,1.82) {Prefix: $1\le x_1\le\cdots\le x_{k-s}$};
\node[slate] at (3.7,1.44) {$x_i\le (k-i+1)u_{i-1}$,\quad $\le M_{k,s}$ choices};
\node[rust,font=\footnotesize\bfseries] at (10.5,1.82) {Tail: $x_{k-s+1}\le\cdots\le x_k$};
\node[slate] at (10.5,1.44) {$\sum 1/x_i=m/N$,\quad $N\le M_{k,s}$};
\draw[->,ink,thick] (3.7,1.15)--(3.7,0.58);
\draw[->,rust,thick] (10.5,1.15)--(10.5,0.58);
\node[ink] at (3.7,0.34) {$\log M_{k,s}\le k\log k + 2^{k-s}\log 2$};
\node[rust] at (10.5,0.34) {Theorem~\ref{thm:main} ($\varepsilon=1$): $\le C_s M_{k,s}$};
\node[jade,font=\footnotesize\bfseries] at (6.8,-0.25)
  {$\Longrightarrow\quad f_k(1,1)\le C_s M_{k,s}^2\quad\Longrightarrow\quad \limsup_{k\to\infty} 2^{-k}\log f_k(1,1)\le 2^{1-s}\log 2 \xrightarrow{s\to\infty} 0$};
\end{tikzpicture}
\caption{\label{fig:tail}Fixed-tail truncation for Corollary~\ref{cor:tail}.
Bounding the first \(k-s\) denominators by Lemma~\ref{lem:greedy}
leaves at most \(M_{k,s}\) prefixes and a tail denominator
\(N\le M_{k,s}\). Applying Theorem~\ref{thm:main} with fixed length
\(s\) and \(\varepsilon=1\) factors out the uncontrolled constant
\(C_s\) before letting \(k\to\infty\) and then \(s\to\infty\).}
\end{figure}

\begin{proof}[Proof of Corollary~\ref{cor:tail}]
By induction from \(u_0=1\) and \(u_{j+1}=u_j(u_j+1)\le 2u_j^2\), we
have \(u_j\le 2^{2^j-1}\), so \(\log u_j\le (2^j-1)\log 2\) for all
\(j\ge0\). Fix an integer tail length \(s\ge1\) and let \(k>s\). By
Lemma~\ref{lem:greedy}, any solution counted by \(f_k(1,1)\) has its
prefix \((x_1,\ldots,x_{k-s})\) bounded entrywise by
\(1\le x_i\le (k-i+1)u_{i-1}\). Hence both the number of valid prefixes
and the reduced denominator \(N\) of the remaining sum
\(1-\sum_{i=1}^{k-s}1/x_i=m/N\) (which divides \(\prod_{i=1}^{k-s}x_i\))
are at most
\[
  M_{k,s}:=\prod_{i=1}^{k-s}(k-i+1)u_{i-1}.
\]
Taking logarithms gives
\[
  \log M_{k,s}
  \le (k-s)\log k + \sum_{i=0}^{k-s-1}(2^i-1)\log 2
  \le k\log k + 2^{k-s}\log 2.
\]
For each fixed prefix, the remaining \(s\)-term tail
\((x_{k-s+1},\ldots,x_k)\) represents \(m/N\) (dropping the ordering
constraint \(x_{k-s}\le x_{k-s+1}\) across the cut), so the number of
completions is at most \(F_s(N)\). Applying Theorem~\ref{thm:main} with
\(s\) terms and \(\varepsilon=1\) gives \(F_s(N)\le C_s N\le C_s M_{k,s}\)
for a constant \(C_s\) depending only on \(s\) (see Figure~\ref{fig:tail}).
Multiplying by the at most \(M_{k,s}\) prefixes yields
\(f_k(1,1)\le C_s M_{k,s}^2\), whence
\[
  \limsup_{k\to\infty} 2^{-k}\log f_k(1,1)
  \le \limsup_{k\to\infty} 2^{-k}\bigl(\log C_s + 2k\log k + 2^{k-s+1}\log 2\bigr)
  = 2^{1-s}\log 2.
\]
Letting \(s\to\infty\) yields \(\limsup_{k\to\infty} 2^{-k}\log f_k(1,1)\le 0\).
For \(k\ge3\), the greedy tuple \((u_0+1,\ldots,u_{k-2}+1,u_{k-1})\) is
strictly increasing (since \(u_{k-2}\ge 2\) gives
\(u_{k-1}=u_{k-2}(u_{k-2}+1)>u_{k-2}+1\)) and sums to \(1\). Thus the
count of strictly increasing representations lies between \(1\) and
\(f_k(1,1)\) for all \(k\ge3\) (while \(f_k(1,1)\ge1\) for all
\(k\ge1\)), so both counts have logarithm \(o(2^k)\).
\end{proof}

\medskip\noindent\textbf{Obstructions to sharper scales.}
It is instructive to pinpoint exactly where the present method stops
short of the sharper conjectures in both regimes. For fixed \(k\),
Elsholtz and Planitzer~\cite[Conjecture~1]{EP21} propose the upper
bound \(\exp(O_{m,k}(\log N/\log\log N))\) for fixed \(m,k\). Notice
that the divisor-weight reduction \eqref{eq:gcd} is \emph{not} the
obstruction to reaching this scale: by Wigert's elementary bound, for
large \(x\) and \(g\le x\), primes \(p\le\sqrt{\log x}\) have
\(v_p(g)\le\log x/\log 2\) and hence contribute at most
\(O(\sqrt{\log x}\log\log x)\) to \(\log\tau(g)\), while the
remaining prime exponents satisfy
\(\sum_{p>\sqrt{\log x}}v_p(g)\le 2\log x/\log\log x\), and
\(v+1\le 2^v\) yields a contribution at most
\((2\log 2)\log x/\log\log x\). Thus an upper bound of scale
\(\exp(O_k(\log N/\log\log N))\) for \(f_k(1,N)\) alone would
immediately propagate to \(F_k(N)\).

The true obstruction lies in the parameter choice \eqref{eq:r}. A
smaller exponent \(\eta\) requires taking a larger relative fibre
power \(r\), which changes the ambient variety \(W^\circ\), its log
resolutions \(W\) and \(W'\), the big line bundle section, and the
exceptional set \(Z\) produced by Theorem~\ref{thm:vojta}. Even the non-concentration
estimate \eqref{eq:thin} in Lemma~\ref{lem:escape} applies only to a
fixed constructible family \(R\). Lowering \(\eta\) to order
\(1/\log\log H\) would therefore require explicit, quantitative control
over how both the exceptional locus and the \(O(1)\) error in~\eqref{eq:V}
depend on the dimension and complexity of \(W'\).

Similarly, in the growing-\(k\) regime of Corollary~\ref{cor:tail}, the
constant \(C_s\) supplied by Theorem~\ref{thm:main} is completely
uncontrolled as the tail length \(s\to\infty\). Unless one can let
\(s\) grow linearly with \(k\) while keeping \(C_s\) sub-doubly
exponential in \(s\), the fixed-tail argument cannot rule out the
boundary \(\log f_k(1,1)\gg (2-\delta)^k\) or improve \(o(2^k)\) to
\(O((2-\delta)^k)\) for some fixed \(\delta>0\).

\end{document}